\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,xcolor}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{0,43,93}
\hypersetup{hypertexnames=false,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={A conductor criterion for bias in non-CM elliptic-curve sign races},
  pdfauthor={Research note}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ord}{\operatorname{ord}}
\setlist{itemsep=4pt,topsep=6pt}
\title{Bias in non-CM elliptic-curve sign races}
\author{Tang Wuji}
\begin{document}
\maketitle
\begin{abstract}
For a fixed non-CM elliptic curve over $\mathbb Q$, we study the race
between positive and negative Frobenius traces. We first evaluate the
alternating average $\beta_E$ of the odd symmetric-power root numbers.
The local formulas imply, without analytic conjectures, that
$\beta_E\ne0$ exactly when the conductor exponent at $2$ is $3$, $5$,
or $7$. Its nonzero values lie in $\{\pm1/6,\pm1/2\}$.
Under GRH, simplicity and linear independence of zeros, two explicitly
stated transfer hypotheses, and eventual minimal central vanishing, 
we give a conditional passage to the actual prime-counting race.
\end{abstract}
\section{Introduction: current progress and conjectures}\label{sec:intro}

\subsection{The question and the established first-order result}
Let $E/\mathbb Q$ be an elliptic curve without complex multiplication.
At a prime of good reduction put
$a_p(E)=p+1-\#E(\mathbb F_p)$. We compare
\[
 D_E(x)=\#\{p\le x:a_p(E)>0\}-\#\{p\le x:a_p(E)<0\}.
\]
The question is how often $D_E(x)$ is positive when $x$ is measured
logarithmically. This is a prime number race: equal first-order densities
of the competing sets do not determine how often one counting function leads.

The Sato--Tate theorem gives asymptotic density $1/2$ to each sign of $a_p$,
and hence $D_E(x)=o(\pi(x))$. This does not determine the sign of the
error term or the existence of its logarithmic sign density.
The analytic setting has also advanced substantially since the original
heuristic: Newton and Thorne prove automorphy of all symmetric powers
of a non-CM holomorphic eigenform \cite{NT}. In particular, the
symmetric-power analytic continuation and functional equations used here
are available for non-CM elliptic curves over $\mathbb Q$.
GRH and the zero-independence assumptions used below remain conjectural.

\subsection{The sign-race heuristic and related theorems}
Sarnak's analysis of the races discussed by Mazur expands the sign
function in Sato--Tate characters and introduces the zeros of all
symmetric-power $L$-functions \cite{Sarnak}. Its no-bias prediction for
non-CM curves is that
\[
 \delta\{x:D_E(x)>0\}=\delta\{x:D_E(x)<0\}=\frac12.
\]
The motivation is the divergence of the variances of successive
character truncations. We refer to this as the \emph{no-bias heuristic},
not as a proved consequence of Sato--Tate or GRH.
Devin's discussion likewise describes the non-CM sign race as expected
to be unbiased \cite[Section 2.1]{Devin}.

A related but different statistic is the weighted trace sum
$\sum_{p\le x}a_p/\sqrt p$. After multiplication by $\log x/\sqrt x$,
its fixed-curve model has mean $1-2r_1$, where $r_1$ is the analytic
rank. Fiorilli proves conditional links between large analytic rank
and strong bias for a weighted elliptic-curve race \cite{Fiorilli}.
Those results do not identify the density for $D_E(x)$.
In particular, the analytic rank of $E$ alone does not specify the
mean of the sign-function expansion.

There are general limiting-distribution theorems involving infinitely
many $L$-functions. Devin's theorem imposes the summability condition
$\sum_m |c_m|d_m\log q_m<\infty$, with $d_m$ the degree and $q_m$
the analytic conductor \cite[Theorem 2.2]{Devin}. The sign coefficients
in this note have size $1/m$ on odd indices, while the symmetric-power
degrees grow with $m$, so that theorem does not directly cover this case.
Its finite-family specialization does provide the fixed-truncation
framework used below.

\section{Notation, hypotheses, and main theorems}\label{sec:setup}

\subsection{The race, reduction, and character truncations}
All prime sums omit primes dividing the conductor $N_E$.
Write $f_2=v_2(N_E)$, with $v_2(2)=1$. A curve is \emph{semistable}
if every prime has good or multiplicative reduction; over $\mathbb Q$
this is equivalent to $N_E$ being squarefree. Good, multiplicative,
and additive reduction have conductor exponent $0$, $1$, and at least
$2$, respectively. At $2$ the possible exponents are
$0,1,2,3,4,5,6,7,8$; the odd additive exponents are $3,5,7$
\cite[Section 3.4 and Table 2]{MW}.
Write
\[
 a_p=2\sqrt p\cos\theta_p,\qquad 0<\theta_p<\pi,
 \qquad d\mu_{\rm ST}(\theta)=\frac2\pi\sin^2\theta\,d\theta.
\]
Set $H(\theta)=\sgn(\cos\theta)$, including $H(\pi/2)=0$, and define
\begin{equation}\label{eq:race}
 D(x)=\sum_{p\le x}H(\theta_p),\qquad
 A(x)=\frac{\log x}{\sqrt x}D(x).
\end{equation}
For $\star\in\{>,<,=\}$, the corresponding sign density, when it exists, is
\begin{equation}\label{eq:density}
 \delta_\star(E)=\lim_{Y\to\infty}\frac1Y
   \int_{\log2}^{Y}\mathbf1_{\{D(e^y)\,\star\,0\}}\,dy .
\end{equation}
We use $\delta_+$, $\delta_-$, and $\delta_0$ for these three densities.

The Sato--Tate characters are
$U_n(\cos\theta)=\sin((n+1)\theta)/\sin\theta$. Define
\begin{equation}\label{eq:coeff}
 c_{2k}=0,\qquad
 c_{2k+1}=\frac2\pi(-1)^k
       \left(\frac1{2k+1}+\frac1{2k+3}\right)\quad(k\ge0).
\end{equation}
Thus $c_1=8/(3\pi)$. The truncations are
\begin{equation}\label{eq:trunc}
 H_M(\theta)=\sum_{\substack{n\le M\\n\ {\rm odd}}}c_nU_n(\cos\theta),
 \qquad
 A_M(x)=\frac{\log x}{\sqrt x}\sum_{p\le x}H_M(\theta_p).
\end{equation}
Section~\ref{sec:coeffproof} verifies the coefficient formula.

\subsection{Symmetric-power data and analytic inputs}
Let $L_n(s)=L(s,\Sym^n E)$ be in \emph{unitary normalization}, so its
functional equation has center $1/2$. Write $N_n$ for its finite
conductor, $\varepsilon_n\in\{-1,1\}$ for its root number, and
\[
 r_n=\ord_{s=1/2}L_n(s).
\]
No identification of analytic and algebraic ranks is needed in this paper.
For the classical Hasse--Weil normalization,
$r_1=\ord_{s=1}L(E,s)$.

For odd $n$ let $w_{p,n}$ be the local root number at a finite prime $p$,
and let $w_{\infty,n}$ be the real-place factor. Put
\begin{equation}\label{eq:localproduct}
 \varepsilon_n=w_{\infty,n}\prod_{p\mid N_E}w_{p,n},\qquad
 F(n)=\prod_{\substack{p\mid N_E\\p\ne2}}w_{p,n}.
\end{equation}
The product over an empty set is $1$; good primes have local factor $1$.
The arithmetic parameter is
\begin{equation}\label{eq:beta}
 \beta_E=\lim_{K\to\infty}\frac1K
       \sum_{k=0}^{K-1}(-1)^k\varepsilon_{2k+1}.
\end{equation}
Theorem~\ref{thm:local} proves that this limit always exists in the
present setting.

\paragraph{(A) Analytic background.}
We use the standard Euler products, entire completed functions of order
one, functional equations, and gamma factors for the symmetric powers.
For odd $n$ the completion, up to a constant, is
\begin{equation}\label{eq:completion}
 \Lambda_n(s)=N_n^{s/2}
       \prod_{j=0}^{(n-1)/2}\Gamma_{\mathbb C}(s+j+1/2)L_n(s),
 \qquad \Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s).
\end{equation}
The coefficients $\lambda_n(m)$ of $-L'_n/L_n(s)$ satisfy
$|\lambda_n(m)|\le(n+1)\Lambda_{\rm vM}(m)$, where
$\Lambda_{\rm vM}$ is the von Mangoldt function, and
$\log N_n=O_E(n)$. We retain (A) as an explicit list of analytic inputs;
it is not an extra automorphy conjecture in the present setting
\cite{NT,MW,DMW}.

\paragraph{(GRH) Generalized Riemann hypothesis.}
Every nontrivial zero of every $L_n$, $n\ge1$, has real part $1/2$.
Write these zeros as $1/2+i\gamma_n$, with multiplicities.
Even symmetric powers are included because the prime-square correction
in Section~\ref{sec:efproof} uses them.

\paragraph{(LI) Simplicity and joint linear independence.}
The noncentral zeros of the odd symmetric powers are simple, and their
positive ordinates, indexed across all odd $n$, are linearly independent
over $\mathbb Q$. Central zeros are excluded from this hypothesis.

For a fixed $M$, define
\begin{align}
 m_M&=\sum_{\substack{n\le M\\n\ {\rm odd}}}c_n(1-2r_n),
       \label{eq:mean}\\
 B_n&=\sum_{\gamma_n>0}\frac1{1/4+\gamma_n^2},\qquad
 \sigma_M^2=2\sum_{\substack{n\le M\\n\ {\rm odd}}}c_n^2B_n,
       \label{eq:variance}\\
 Z_M&=m_M-2\Rea\sum_{\substack{n\le M\\n\ {\rm odd}}}
          c_n\sum_{\gamma_n>0}
                  \frac{W_{n,\gamma_n}}{1/2+i\gamma_n}.
       \label{eq:model}
\end{align}
The $W_{n,\gamma_n}$ are independent random variables uniform on the unit
circle. Each fixed-$M$ series converges in $L^2$; $\E Z_M=m_M$ and
$\Var Z_M=\sigma_M^2$. The factor $2$ in \eqref{eq:variance}
follows from $\Var(2\Rea(bW))=2|b|^2$.
In statements not assuming (LI), the sum defining $B_n$ counts
zeros with multiplicity. Let $\Phi$ denote the standard normal
distribution function.

\subsection{The two additional transfer hypotheses}
For sufficiently large $Y$, put
\begin{equation}\label{eq:cutoff}
 M=M(Y)=\lfloor Y/\log Y\rfloor .
\end{equation}
Call a height $T=T(Y)$ \emph{admissible} if
\begin{equation}\label{eq:admissible}
 e^{3Y}\le T\le e^{3Y}+1,\qquad
 |T-\gamma_n|\ge Y^{-5}
 \quad(1\le n\le2M,\ \gamma_n>0).
\end{equation}
Lemma~\ref{lem:ef} proves the existence of admissible heights for every
sufficiently large $Y$. The hypotheses below concern one such selection
$Y\mapsto T(Y)$. Define the finite real sum
\begin{align}
 F_Y(y)&=-2\Rea\sum_{\substack{n\le M\\n\ {\rm odd}}}c_n
                   \sum_{0<\gamma_n\le T}
                   \frac{e^{i\gamma_n y}}{1/2+i\gamma_n},
                    \label{eq:finitezero}\\
 v_Y&=2\sum_{\substack{n\le M\\n\ {\rm odd}}}c_n^2
                   \sum_{0<\gamma_n\le T}\frac1{1/4+\gamma_n^2}.
                    \label{eq:finitevariance}
\end{align}

\paragraph{(AT) Signed angular-tail cancellation.}
Assume
\begin{equation}\tag{AT}\label{eq:AT}
 \frac1Y\int_Y^{2Y}|A(e^y)-A_{M(Y)}(e^y)|^2\,dy=o(v_Y).
\end{equation}
This hypothesis concerns a signed sum over primes. An unsigned
Sato--Tate discrepancy bound does not imply it.

\paragraph{(ZC) Weighted zero-correlation cancellation.}
Let $J_Y$ contain the pairs $j=(n,\gamma_j)$ for odd $n\le M$ and both
signs of each nonzero ordinate with $|\gamma_j|\le T$. Put
\[
 b_j=-\frac{c_n}{1/2+i\gamma_j},\qquad
 I_Y(u)=\frac1Y\int_Y^{2Y}e^{iuy}\,dy
       =\frac{e^{2iYu}-e^{iYu}}{iYu}\quad(u\ne0).
\]
For every fixed integer $k\ge1$, assume
\begin{equation}\tag{ZC}\label{eq:ZC}
 \sum_{\substack{j_1,\ldots,j_k\in J_Y\\
                  \gamma_{j_1}+\cdots+\gamma_{j_k}\ne0}}
       b_{j_1}\cdots b_{j_k}
       I_Y(\gamma_{j_1}+\cdots+\gamma_{j_k})
       =o(v_Y^{k/2}).
\end{equation}
This is cancellation in the entire signed or complex sum, not a
termwise absolute bound. Ordinary (LI) identifies the exact resonances
but gives no estimate for this sum of nonzero, possibly very small,
frequencies.

\paragraph{(MIN) Optional minimal central vanishing.}
For the root-number applications only, assume
\begin{equation}\tag{MIN}\label{eq:MIN}
 r_n=(1-\varepsilon_n)/2
       \quad\text{for all but finitely many odd }n.
\end{equation}
The functional equation forces the parity of $r_n$, not this equality.
This assumption concerns increasing symmetric powers of a fixed curve;
it is separate from rank conjectures in families of varying elliptic curves.

\subsection{Main theorems}

\begin{theorem}[Arithmetic classification of the root-number average]
\label{thm:local}
For a non-CM elliptic curve $E/\mathbb Q$, the sequence of global
root numbers $\varepsilon_n$ on odd degrees has period dividing $24$.
The average in \eqref{eq:beta} exists and is
\begin{equation}\label{eq:localcriterion}
 \beta_E=
 \begin{cases}
  0,& f_2\notin\{3,5,7\},\\[3pt]
  -\bigl(F(3)+F(7)+F(11)\bigr)/6,& f_2\in\{3,5,7\}.
 \end{cases}
\end{equation}
Consequently,
\[
 \beta_E\ne0\ \Longleftrightarrow\ f_2\in\{3,5,7\},\qquad
 \beta_E\in\{0,\pm1/6,\pm1/2\}.
\]
This is an arithmetic assertion about root numbers. It does not
assume GRH, (LI), (AT), (ZC), or (MIN), and does not by itself assert
anything about the logarithmic sign density of $D_E$.
\end{theorem}

\begin{theorem}[Variance and the iterated model limit]\label{thm:model}
Under (A) and (GRH),
\begin{equation}\label{eq:spectral}
 B_n\sim\frac n2\log n
       \quad(n\to\infty,\ n\ {\rm odd}),\qquad
 \sigma_M^2\sim\frac4{\pi^2}(\log M)^2.
\end{equation}
Under (LI), if $m_M/\sigma_M\to\lambda\in\mathbb R$, then
\[
 \frac{Z_M-m_M}{\sigma_M}\Longrightarrow N(0,1),
 \qquad \Pp(Z_M>0)\longrightarrow\Phi(\lambda).
\]
The same value is the iterated truncation limit:
\[
 \lim_{M\to\infty}\lim_{Y\to\infty}
   \frac1Y\int_{\log2}^Y
          \mathbf1_{\{A_M(e^y)>0\}}\,dy=\Phi(\lambda).
\]
This last assertion does not interchange the two limits.
\end{theorem}

\begin{theorem}[Conditional density for the actual race]\label{thm:density}
Assume (A), (GRH), (LI), (AT), and (ZC), with an admissible selection
of heights as above. If $m_M/\sigma_M\to\lambda\in\mathbb R$, then
the densities in \eqref{eq:density} exist and
\begin{equation}\label{eq:main}
 \delta_+(E)=\Phi(\lambda),\qquad
 \delta_-(E)=1-\Phi(\lambda),\qquad
 \delta_0(E)=0.
\end{equation}
In particular, $m_M=o(\log M)$ gives an unbiased race.
\end{theorem}

\begin{theorem}[Conditional conductor criterion for the actual race]
\label{thm:root}
Assume (A), (GRH), (LI), (AT), (ZC), and (MIN). Then
\begin{equation}\label{eq:conductor-density}
 \delta_+(E)=\Phi(\beta_E),\qquad
 \delta_-(E)=1-\Phi(\beta_E),\qquad \delta_0(E)=0,
\end{equation}
where $\beta_E$ is explicitly given by \eqref{eq:localcriterion}.
In particular,
\[
 \delta_+(E)\ne\tfrac12
       \quad\Longleftrightarrow\quad v_2(N_E)\in\{3,5,7\}.
\]
When $\beta_E>0$ positive traces lead more often, and when
$\beta_E<0$ negative traces lead more often. The favored side has
logarithmic density $\Phi(1/6)=0.5661838326\ldots$ or
$\Phi(1/2)=0.6914624613\ldots$.
\end{theorem}

\begin{proposition}[The correction without minimal vanishing]
\label{prop:excess}
Put $q_n=r_n-(1-\varepsilon_n)/2$ for odd $n$ and suppose
\begin{equation}\label{eq:eta}
 \eta_E=\lim_{M\to\infty}\frac1{\log M}
         \sum_{\substack{n\le M\\n\ {\rm odd}}}c_nq_n
\end{equation}
exists and is finite. Under (A), (GRH), (LI), (AT), and (ZC),
\[
 \delta_+(E)=\Phi(\beta_E-\pi\eta_E).
\]
Thus the general criterion under these hypotheses is
$\beta_E-\pi\eta_E\ne0$. The weaker requirement
$\sum_{n\le M,\ n\ {\rm odd}}c_nq_n=o(\log M)$ suffices for
Theorem~\ref{thm:root}; (MIN) implies it.
\end{proposition}

\section{Proofs}\label{sec:proofs}

\subsection{Local root numbers and the conductor classification}
\label{sec:localproof}

\begin{lemma}[Local periods over $\mathbb Q$]\label{lem:periods}
For odd $n$, the local signs have the following properties.
\begin{enumerate}[label=(\roman*)]
\item At every odd prime, $w_{p,n}$ is periodic in $n$ modulo $12$.
\item If $f_2\notin\{3,5,7\}$, then $w_{2,n}$ is periodic in $n$
modulo $12$.
\item If $f_2\in\{3,5,7\}$, then, writing $w=w_{2,1}$,
\begin{equation}\label{eq:exceptional-local}
\begin{array}{c|rrrr}
 n\bmod8&1&3&5&7\\ \hline
 w_{2,n}&w&-1&w&1.
\end{array}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
We extract the periods from the local calculations, treating each
possible reduction type. At good primes the sign is $1$. At
multiplicative primes it is $w_{p,1}$ for every odd $n$. At additive,
potentially multiplicative primes it is $w_{p,1}^{(n+1)/2}$, hence has
period dividing $4$ \cite[Section 4.3]{MW}.

For potentially good reduction with cyclic inertia, the abelian Weil
image case has sign $w_{p,1}$ for $n\equiv1\pmod4$ and $1$ for
$n\equiv3\pmod4$. In the nonabelian case the formulas have period
dividing $4$ or $12$ \cite[Propositions 5.1 and 6.1]{DMW}.
These cases apply at every residue characteristic. At an odd prime the
only additional inertia case is the nonabelian group $C_3\rtimes C_4$
at $3$. Writing $a=v_3(N_E)$, its formula over $\mathbb Q_3$ is
\[
 w_{3,n}=\begin{cases}
 w_{3,1},&n\equiv1,3\pmod6,\\
 (-1)^{a(n+1)/6},&n\equiv5\pmod6,
 \end{cases}
\]
which has period dividing $12$ \cite[Section 11.3]{DMW}.
This proves (i).

It remains to analyze the two noncyclic inertia groups at $2$.
For inertia $Q_8$, Proposition 8.2 of \cite{DMW} gives
\[
 w_{2,n}=w_{2,1}^{(n+1)/2}
   (-1)^{f_2\mathbf1_{\{n\equiv3\pmod8\}}}.
\]
If $f_2$ is even this is periodic modulo $4$; if it is odd it gives
\eqref{eq:exceptional-local}.

For inertia $\mathrm{SL}_2(\mathbb F_3)$, the formula in
\cite[Section 10.1]{DMW} is $(w,(-1)^{a'},w,1)$ on the four odd
classes modulo $8$. Here $a'$ is the conductor exponent after the
totally tamely ramified cubic extension which reduces inertia to
$Q_8$. In both fields the inertia-fixed subspace is zero, so the tame
conductor is $2$. The Swan conductor is multiplied by the ramification
index $3$ under this tame base change. Hence
\[
 a'=2+3(f_2-2)=3f_2-4\equiv f_2\pmod2.
\]
This again gives period $4$ when $f_2$ is even and
\eqref{eq:exceptional-local} when $f_2$ is odd.

Finally, odd additive conductor exponent at $2$ forces one of these
two noncyclic cases. Indeed, in the cyclic potentially good cases the
Weil representation is either a sum of a character and its inverse,
or induced from a character of an unramified quadratic extension;
its conductor exponent is even. In the additive potentially
multiplicative case it is twice the conductor of the ramified
quadratic character, also even. Equivalently, the conductor tables
in \cite[Section 3.4, Tables 2 and 4]{MW} give the odd additive
possibilities $3,5,7$, all with noncyclic inertia. The remaining
cases at $2$ have already been treated. This proves (ii) and (iii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Let $s(n)=(-1)^{(n-1)/2}$ for odd $n$. The archimedean factor is
$w_{\infty,n}=-\left(\frac{-2}{n}\right)$
\cite[Section 4.3]{MW}. Consequently
\[
 h(n):=s(n)w_{\infty,n}=-\left(\frac2n\right),\qquad
 \bigl(h(1),h(3),h(5),h(7)\bigr)=(-1,1,1,-1).
\]
Here the symbols are the usual quadratic symbols on odd positive
integers. In particular, $h(n+12)=-h(n)$.
Lemma~\ref{lem:periods} shows that all global factors have combined
period dividing $24$. Thus
\begin{equation}\label{eq:period-average}
 \beta_E=\frac1{12}\sum_{\substack{1\le n\le23\\n\ {\rm odd}}}
               h(n)w_{2,n}F(n).
\end{equation}

If $f_2\notin\{3,5,7\}$, the finite product $w_{2,n}F(n)$ has
period dividing $12$. Pair each of the six odd $n$ in $[1,11]$
with $n+12$. Since $h$ changes sign, every pair cancels, proving
$\beta_E=0$.

If $f_2\in\{3,5,7\}$, set $g(n)=h(n)w_{2,n}$. By
\eqref{eq:exceptional-local} its values are
\[
\begin{array}{c|rrrr}
 n\bmod8&1&3&5&7\\ \hline
 h(n)&-1&1&1&-1\\
 w_{2,n}&w&-1&w&1\\
 g(n)&-w&-1&w&-1.
\end{array}
\]
Therefore
\[
 g(n)+g(n+12)=\begin{cases}
 0,&n\equiv1\pmod4,\\
 -2,&n\equiv3\pmod4.
 \end{cases}
\]
The odd-prime factor $F$ has period dividing $12$. Pairing in
\eqref{eq:period-average} now leaves exactly
\[
 \beta_E=\frac1{12}\bigl(-2F(3)-2F(7)-2F(11)\bigr).
\]
A sum of three numbers in $\{-1,1\}$ is $-3,-1,1$, or $3$,
and cannot be zero. This proves every assertion of the theorem.
Notice that the value $w_{2,1}$ itself cancels from this average.
\end{proof}

The classification is therefore local and effective. Compute the
conductor first. Outside the three exceptional exponents no further
root-number computation is needed for $\beta_E$. Inside them, evaluate
the local signs of $\Sym^3E$, $\Sym^7E$, and $\Sym^{11}E$ at the odd
bad primes, multiply them to obtain $F(3),F(7),F(11)$, and use
\eqref{eq:localcriterion}. These steps compute $\beta_E$, not an
observed or unconditionally known prime-race density.

\subsection{The character coefficients and the mean}\label{sec:coeffproof}

\begin{lemma}[Angular coefficients]\label{lem:coeff}
The coefficients of $H$ in $L^2(\mu_{\rm ST})$ are given by
\eqref{eq:coeff}. In particular,
\[
 c_n=\frac4\pi\frac{(-1)^{(n-1)/2}}n+O(n^{-2})
       \quad(n\ {\rm odd}),\qquad
 \|H-H_M\|_{L^2(\mu_{\rm ST})}^2
       \sim\frac8{\pi^2M}.
\]
\end{lemma}
\begin{proof}
The symmetry $\theta\mapsto\pi-\theta$ makes all even coefficients
zero. For odd $n$, symmetry and the product-to-sum identity give
\[
 c_n=\frac4\pi\int_0^{\pi/2}\sin\theta\sin((n+1)\theta)\,d\theta
 =\frac2\pi\left(\frac{\sin(n\pi/2)}n
                  -\frac{\sin((n+2)\pi/2)}{n+2}\right).
\]
This proves \eqref{eq:coeff} and its asymptotic expansion.
The $U_n$ are an orthonormal basis for the Sato--Tate measure.
Parseval and $\sum_{n>M,\ n\ {\rm odd}}n^{-2}\sim1/(2M)$
give the tail asymptotic.
\end{proof}

The identity
\begin{equation}\label{eq:squareidentity}
 U_n(\cos2\theta)=\sum_{j=0}^{n}(-1)^j
                           U_{2n-2j}(\cos\theta)
\end{equation}
shows that the Sato--Tate average of $U_n(\cos2\theta)$ is $-1$
when $n$ is odd. Removing prime squares from the logarithmic
derivative therefore contributes $+1$ to the normalized prime sum.
Each central zero contributes $-1/(1/2)=-2$.
Their combined contribution is $1-2r_n$, explaining
\eqref{eq:mean}. Section~\ref{sec:efproof} makes this calculation
uniform as the degree grows.

\subsection{The variance asymptotic}\label{sec:varproof}
\begin{proof}[Proof of the variance assertion in Theorem~\ref{thm:model}]

Write the unitary completion as
\[
 \Lambda_n(s)=N_n^{s/2}
   \prod_{j=0}^{(n-1)/2}\Gamma_{\mathbb C}(s+j+1/2)L_n(s),
\]
up to a constant independent of $s$. The finite conductor satisfies
$\log N_n=O_E(n)$: the ramification breaks of the fixed two-dimensional
representation bound those of all its symmetric powers, and each conductor
integrand is bounded by the dimension $n+1$.
For any fixed $a>1/2$, the absolutely convergent Euler product at
$s=1/2+a>1$ gives $L'_n/L_n(s)=O_a(n)$, because each local logarithmic
coefficient has absolute value at most $n+1$. Stirling's formula gives
\[
 \frac{\Lambda_n'}{\Lambda_n}(1/2+a)
   =\frac n2\log n+O_{E,a}(n).
\]
The paired Hadamard product about the central point and GRH imply
\[
 P_n(a):=\sum_{\gamma_n\in\mathbb R}
           \frac{a}{a^2+\gamma_n^2}
       =\frac{\Lambda_n'}{\Lambda_n}(1/2+a).
\]
The central zeros are included. For every real $t$ and $a>1/2$,
\[
 \frac1{2a}\frac{a}{a^2+t^2}
 \le \frac{1/2}{1/4+t^2}
 \le 2a\frac{a}{a^2+t^2}.
\]
Sum these positive inequalities, divide by $n\log n$, let $n\to\infty$,
and then let $a\downarrow1/2$. This squeezes
$P_n(1/2)/(n\log n)$ to $1/2$. Since
$P_n(1/2)=B_n+2r_n$, it remains to check $r_n=o(n\log n)$.

This central-rank estimate also follows from the same log derivative.
Fix $a>1/2$ and an integer $k\ge1$. The estimate
$P_n(a)=(n/2)\log n+O_{E,a}(n)$ holds locally uniformly in complex
$a$ with $\Rea a>1/2$, directly from the Euler product and the gamma
factors. Cauchy's formula therefore allows any fixed number of derivatives.
Applying $(-\partial/\partial(a^2))^{k-1}/(k-1)!$ to $P_n(a)/a$ gives
\[
 \sum_{\gamma_n\in\mathbb R}(a^2+\gamma_n^2)^{-k}
 =\frac{n\log n}{2}\,
   \frac{\binom{2k-2}{k-1}}{4^{k-1}}\,
   a^{-(2k-1)}+O_{E,a,k}(n).
\]
The left side is at least $r_n a^{-2k}$. Hence
\[
 \limsup_{n\to\infty}\frac{r_n}{n\log n}
 \le \frac a2\,\frac{\binom{2k-2}{k-1}}{4^{k-1}}.
\]
Letting $k\to\infty$ makes the right side tend to zero. This proves
the needed rank estimate and \eqref{eq:spectral}. The order of limits here
is $n\to\infty$ for each fixed $k$, followed by $k\to\infty$.

\end{proof}
Consequently,
\[
 \sigma_M^2
 =2\sum_{\substack{n\le M\\n\ {\rm odd}}}c_n^2B_n
 \sim\frac{16}{\pi^2}
        \sum_{\substack{n\le M\\n\ {\rm odd}}}\frac{\log n}{n}
 \sim\frac4{\pi^2}(\log M)^2.
\]
The last step uses
$\sum_{n\le M,\ n\ {\rm odd}}(\log n)/n\sim\frac14(\log M)^2$.
Notice that the proof did not assume minimal central ranks.

\subsection{The independent-phase central limit theorem}\label{sec:cltproof}
\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:model}]

Each summand $X=-2\Rea(c_nW/(1/2+i\gamma_n))$ is bounded by
$4|c_n|\le B:=32/(3\pi)$, independently of $n$ and the zero.
Thus $\E|X|^3\le B\E X^2$. Berry--Esseen, first for finite zero sums
and then by $L^2$ convergence, gives
\[
 \sup_t\left|\Pp\left(\frac{Z_M-m_M}{\sigma_M}\le t\right)-\Phi(t)\right|
 \le \frac{C B}{\sigma_M}.
\]
Evaluating this bound at $-m_M/\sigma_M$ gives
\[
 \left|\Pp(Z_M>0)-\Phi(m_M/\sigma_M)\right|
 \le\frac{CB}{\sigma_M}\longrightarrow0.
\]
The assumed mean ratio therefore gives the claimed limit $\Phi(\lambda)$.
The random sum has no atoms: it includes an independent nonconstant
unit-circle real-part variable with a continuous distribution. For each fixed $M$, the finite-family explicit-formula limiting-distribution theorem under (GRH) and (LI) identifies the logarithmic law of $A_M$ with $Z_M$ \cite[Section 2]{Devin}\cite{Sarnak}. Continuity at zero transfers the strict sign event. Taking $M$ to infinity afterwards proves the iterated limit.

\end{proof}

\subsection{A uniform explicit formula}\label{sec:efproof}

\begin{lemma}[Admissible heights and the growing-degree formula]\label{lem:ef}
Under (A) and (GRH), admissible heights in \eqref{eq:admissible}
exist for every sufficiently large $Y$. For any such selection, uniformly
for $Y\le y\le2Y$,
\begin{equation}\label{eq:uniformEF}
 A_{M(Y)}(e^y)=m_{M(Y)}+F_Y(y)+O_E(1).
\end{equation}
\end{lemma}
\begin{proof}

We give the uniformity details because a fixed-degree statement alone
would not suffice. The local logarithmic coefficients of $L_n$ are bounded
in absolute value by $(n+1)\Lambda_{\rm vM}(m)$, and
$\log N_n=O_E(n)$. The logarithmic derivative at $2+it$, or the usual
local zero-count estimate, bounds the number of zeros of $L_n$ in any
unit height interval by $O_E(n\log((n+2)(|t|+3)))$.
For $1\le n\le2M$, the total number of ordinates in
$[e^{3Y}-1,e^{3Y}+2]$ is $O_E(M^2Y)=O_E(Y^3)$.
Deleting intervals of radius $Y^{-5}$ around these ordinates
removes only $O_E(Y^{-2})$ of the unit interval available for $T$.
Thus admissible heights exist, and at each such height the distance
from all relevant ordinates is at least $Y^{-5}$. All logarithmic derivatives
on the horizontal segments $-1/4\le\Rea s\le1+1/\log x$ at this height
are then bounded by a power of $Y$.

Truncated Perron inversion and a contour shift to $\Rea s=-1/4$ give,
for odd $n\le M$ and $e^{Y/2}\le x\le e^{2Y}$,
\[
 \psi_n(x):=\sum_{m\le x}\lambda_n(m)
 =-\sum_{|\gamma_n|\le T}\frac{x^{1/2+i\gamma_n}}{1/2+i\gamma_n}
   +O_E\bigl(Y^{C_E}(1+x/T)\bigr).
\]
Here $\lambda_n(m)$ is the coefficient of $-L'_n/L_n(s)$.
The bound is uniform in $x$; the possible endpoint term at a prime
power is at most $(n+1)\log x$ and is absorbed in the error.
On the left vertical line, the functional equation bounds the
logarithmic derivative by $O_E(n\log((n+2)(|t|+3)))$.
The Perron residue at zero is also polynomially bounded in $Y$;
for odd $n$ the gamma factor is regular there, and GRH and the paired
product bound $L'_n/L_n(0)$ by $O_E(n\log(n+2))$.
These observations justify the stated polynomial uniformity of the
contour error.

To remove prime squares, use \eqref{eq:squareidentity}.
For odd $n$ its constant term is $-1$. The usual GRH prime-sum bound
for $U_k$, with its conductor and degree dependence retained, is
$O_E(k\sqrt z\,\log^2(z(k+2)))$. Applied to the even terms of the
identity, it gives
\[
 \sum_{p\le\sqrt x}U_n(\cos2\theta_p)\log p
 =-\vartheta(\sqrt x)
   +O_E(n^2x^{1/4}\log^2(x(n+2))).
\]
Omitting the finitely many bad primes changes this by a polynomially
bounded error. Powers of exponent at least three contribute at most
$O_E(nx^{1/3}\log^2x)$. The ordinary prime number theorem for
$\vartheta$ therefore shows that
\[
 B_M(u):=e^{-u/2}\sum_{p\le e^u}H_M(\theta_p)\log p
 =m_M+F_Y(u)+O_E(Y^{C_E}e^{-c_E\sqrt Y})
\]
uniformly for $Y/2\le u\le2Y$, with $c_E>0$.

Finally, partial summation gives exactly
\[
 A_M(e^y)=B_M(y)+y e^{-y/2}
       \int_{\log2}^{y}\frac{e^{u/2}B_M(u)}{u^2}\,du.
\]
The part $u<Y/2$ is exponentially small after a uniform GRH bound
for the prime sums. For the remaining part insert the displayed
explicit formula. For $\rho=1/2+i\gamma$, integration by parts bounds
the contribution of a zero term by
$O(|c_n|/(Y|\rho|^2))$; the boundary at $Y/2$ is exponentially small.
The constant term contributes $O(|m_M|/Y)$.
The paired-product bound gives
\[
 \sum_{\gamma_n\in\mathbb R}\frac1{1/4+\gamma_n^2}
       =O_E(n\log(n+2)),\qquad
 |m_M|\ll_E M\log(M+2).
\]
Consequently the total partial-summation correction is
\[
 O_E\left(\frac1Y\sum_{n\le M}|c_n|n\log(n+2)\right)
 =O_E\left(\frac{M\log(M+2)}Y\right)=O_E(1).
\]
This proves \eqref{eq:uniformEF}.

\end{proof}

\begin{lemma}[The truncated variance]\label{lem:finitevar}
Under (A) and (GRH), for the cutoffs in \eqref{eq:cutoff}--\eqref{eq:admissible},
\[
 v_Y=\sigma_{M(Y)}^2+o(1)
     \sim\frac4{\pi^2}(\log Y)^2.
\]
\end{lemma}
\begin{proof}
Use the logarithmic derivative $P_n(a)$ from the variance proof.
For $\gamma>T$, positivity gives
\[
 \sum_{\gamma_n>T}\frac1{1/4+\gamma_n^2}
 \le \frac{P_n(T)}T
 \ll_E\frac{n\log(n+T)}T.
\]
Indeed $P_n(T)/T$ contains both signs of every noncentral ordinate,
and $2/(T^2+\gamma^2)\ge1/(1/4+\gamma^2)$ when $\gamma>T$.
The bound for $P_n(T)$ follows directly from the gamma factors and
the absolutely convergent Euler product at $1/2+T$.
The omitted part of the variance is therefore
\[
 O_E\left(\frac{\log(M+2)\log(M+T)}T\right)=o(1).
\]
Now apply Theorem~\ref{thm:model} and $\log M(Y)\sim\log Y$.
\end{proof}

\subsection{Transfer to the actual sign density}\label{sec:transferproof}
\begin{proof}[Proof of Theorem~\ref{thm:density}]

Replace each positive-zero phase in $F_Y$ by an independent uniform
unit-circle variable, and let $G_Y$ be the resulting real random variable.
It has mean zero and variance $v_Y$. The earlier bounded-summand
Berry--Esseen argument gives
$G_Y/\sqrt{v_Y}\Rightarrow N(0,1)$.
Moreover, Hoeffding's inequality gives
$\E\exp(tG_Y/\sqrt{v_Y})\le\exp(t^2)$ for real $t$,
so the normalized moments of every fixed order converge to the Gaussian
moments.

Expanding $F_Y(y)^k$ gives exactly a finite sum over the signed zero
frequencies. By LI, the zero-frequency terms are precisely those with
balanced occurrences of each positive ordinate and its negative. Those
are also precisely the terms surviving expectation in $G_Y^k$.
Hypothesis (ZC) therefore gives
\[
 \frac1Y\int_Y^{2Y}
       \left(\frac{F_Y(y)}{\sqrt{v_Y}}\right)^k\,dy
       -\E\left(\frac{G_Y}{\sqrt{v_Y}}\right)^k\longrightarrow0.
\]
The Gaussian is moment-determinate. The method of moments now proves
that $F_Y(y)/\sqrt{v_Y}$, for $y$ uniform on $[Y,2Y]$,
converges in distribution to $N(0,1)$.

By (AT), Lemma~\ref{lem:ef}, and Chebyshev's inequality,
\[
 \frac{A(e^y)-m_{M(Y)}-F_Y(y)}{\sqrt{v_Y}}
       \longrightarrow0
\]
in probability on the same logarithmic blocks. Lemma~\ref{lem:finitevar} gives $v_Y\sim\sigma_{M(Y)}^2$, so Slutsky's theorem yields
\[
 \frac{A(e^y)}{\sqrt{v_Y}}\Rightarrow N(\lambda,1).
\]
This normal law has no atom at zero. Thus the positive, negative, and
zero proportions on $[Y,2Y]$ tend to $\Phi(\lambda)$,
$1-\Phi(\lambda)$, and $0$, respectively.
Decompose $[\log2,Y]$ into $[Y/2,Y]$, $[Y/4,Y/2]$, and so on.
For any $\epsilon>0$, every sufficiently large block has sign-proportion
error at most $\epsilon$; the bounded initial segment has relative
length tending to zero. This transfers the sign limits to $[\log2,Y]$. Since $A(e^y)$ and $D(e^y)$ have the same sign, these
are the required actual logarithmic densities.

\end{proof}

\subsection{Root numbers and the conditional cases}\label{sec:rootproof}
\begin{proof}[Proof of Theorem~\ref{thm:root}]

The arithmetic theorem gives a periodic sequence
$b_k=(-1)^k\varepsilon_{2k+1}$ with mean $\beta_E$. Its centered
partial sums are bounded. Summation by parts therefore gives
\[
 \sum_{k=0}^{K-1}\frac{b_k}{2k+1}
       =\frac{\beta_E}{2}\log K+O_E(1).
\]
The same leading term holds with denominator $2k+3$, since the
difference of the two reciprocal sequences is absolutely summable.
Thus the exact coefficient formula yields
\begin{equation}\label{eq:rootmean-asymptotic}
 \sum_{\substack{n\le M\\n\ {\rm odd}}}c_n\varepsilon_n
       =\frac{2\beta_E}{\pi}\log M+O_E(1).
\end{equation}
Under (MIN), $1-2r_n=\varepsilon_n$ except at finitely many indices,
which change the mean by a bounded constant. Hence
$m_M=(2\beta_E/\pi)\log M+O_E(1)$. Since
$\sigma_M\sim(2/\pi)\log M$, their ratio tends to $\beta_E$.
Theorem~\ref{thm:density} gives the density formula, and
Theorem~\ref{thm:local} gives its conductor classification.
The direction and stated percentages follow because $\Phi$ is
strictly increasing and $\Phi(0)=1/2$.

\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:excess}]
The functional equation gives $r_n\equiv(1-\varepsilon_n)/2\pmod2$,
so each excess $q_n$ is a nonnegative even integer. Nevertheless, the
coefficients $c_n$ alternate in sign, and their weighted sum can have
either sign. The exact identity
\[
 m_M=\sum_{\substack{n\le M\\n\ {\rm odd}}}c_n\varepsilon_n
          -2\sum_{\substack{n\le M\\n\ {\rm odd}}}c_nq_n
\]
and \eqref{eq:rootmean-asymptotic} imply
\[
 \frac{m_M}{\sigma_M}\longrightarrow\beta_E-\pi\eta_E.
\]
Apply Theorem~\ref{thm:density}. Under (MIN), only finitely many
$q_n$ are nonzero, giving $\eta_E=0$; the stated weaker condition
also gives $\eta_E=0$ directly.
\end{proof}


\begin{thebibliography}{9}
\bibitem{Sarnak}
P. Sarnak, \emph{Letter to Barry Mazur on Chebyshev's bias for
$\tau(p)$}, November 2007, with 2008 additions.
\url{https://web.math.princeton.edu/sarnak/MazurLtrMay08.PDF}.

\bibitem{NT}
J. Newton and J. A. Thorne, \emph{Symmetric power functoriality for
holomorphic modular forms, II}, arXiv:2009.07180, version 2 (2021).
\url{https://arxiv.org/abs/2009.07180}.

\bibitem{Devin}
L. Devin, \emph{Discrepancies in the distribution of Gaussian primes},
arXiv:2105.02492, version 3 (2025), especially Sections 2 and 6.
\url{https://arxiv.org/abs/2105.02492}.

\bibitem{Fiorilli}
D. Fiorilli, \emph{Elliptic curves of unbounded rank and Chebyshev's bias},
arXiv:1304.8011 (2013).
\url{https://arxiv.org/abs/1304.8011}.

\bibitem{MW}
P. Martin and M. Watkins, \emph{Symmetric powers of elliptic curve
$L$-functions}, arXiv:math/0604095 (2006), especially Table 4 and Section 4.3.
\url{https://arxiv.org/abs/math/0604095}.

\bibitem{DMW}
N. Dummigan, P. Martin and M. Watkins, \emph{Euler factors and local root
numbers for symmetric powers of elliptic curves}, Pure and Applied
Mathematics Quarterly \textbf{5} (2009), 1311--1341,
especially Propositions 5.1, 6.1, 8.2 and Sections 10.1 and 11.3.
\url{https://archive.intlpress.com/site/pub/files/_fulltext/journals/pamq/2009/0005/0004/PAMQ-2009-0005-0004-a005.pdf}.


\end{thebibliography}
\end{document}